\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem}
\usepackage[expansion=false]{microtype}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=1.1in]{geometry}

\newtheoremstyle{named}{}{}{\itshape}{}{\bfseries}{.}{ }{\thmnote{#3}}
\newtheoremstyle{namedup}{}{}{\normalfont}{}{\bfseries}{.}{ }{\thmnote{#3}}
\theoremstyle{named}
\newtheorem*{named}{Statement}
\theoremstyle{namedup}

\setlist{leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]

\title[A projection-profile form of Mrs. Gerber's lemma]{A sharp projection-profile form of Mrs. Gerber's lemma and a balanced-law reduction for entropic PFR}
\author{Thomas Shanahan}
\address{Independent}
\thanks{ORCID \href{https://orcid.org/0009-0002-8914-5603}{0009-0002-8914-5603}. AI systems contributed to this work, as described under ``Verification and disclosure''. Programs: \href{https://github.com/tee-20190/projection-profile-mgl-balanced-pfr}{github.com/tee-20190/projection-profile-mgl-balanced-pfr}.}
\date{3 January 2027}
\hypersetup{pdftitle={A sharp projection-profile form of Mrs. Gerber's lemma and a balanced-law reduction for entropic PFR},pdfauthor={Thomas Shanahan}}

\begin{document}

\begin{abstract}
We determine the least possible entropy of an independent sum when one summand has a prescribed lower convex profile of linear projection entropies and the other has prescribed entropy and admits an ordered flag. The first summand is arbitrary. The extremal value is a separable binary variational problem, attained by products. Minimizing the binary XOR curve in one variable after subtracting a linear term supplies a concave function with a family of affine supports in the order required by summation by parts.

This gives a sharp, dimension-free comparison of the distance to a subspace with a tilted entropy functional, and the exact constant $C_*$ for a common subspace across arbitrary ensembles of individually ordered laws, even in different bases. Separately, we reduce the \textbf{unrestricted} best constant, without loss, to single laws of entropy $n/2$ having entropy at least $r/2$ in every rank-$r$ projection. A cubic graph shows why even the best single flag can lose an unbounded factor on precisely this class. An appendix treats exchangeable laws, where the additive logarithmic error in the bound of the Information Theory Collaboration \cite{ITC2026} is replaced by a factor $1-O(\log n/n)$, and extends the bound to conditional mixtures with one common subspace. No improvement to the best known covering exponent for Marton's conjecture is claimed.
\end{abstract}

\maketitle

\section{Notation and results}

All entropies are in bits. All random variables are finite. Put $G=\mathbb F_2^n$. For a pair $(X,T)$, let $h_X=H(X\mid T)$ and use an independent copy $(X',T')$. Define
\[
A_T(X)=\min_{L\le G}\{2H(X\bmod L\mid T)+\dim L-h_X\},\qquad
R_T(X)=H(X+X'\mid T,T')-h_X.
\]

The same $L$ is used at every label. Suppress a constant label. The unconditional functional is $A(X)=2\min_L d(X,U_L)$ in the entropic Ruzsa metric convention $d(X,Y)=H(X+Y)-(H(X)+H(Y))/2$ for independent inputs.

For $0\le k\le n$ minimize $H(QX\mid T)$ over rank-$k$ binary linear maps $Q$, obtaining $e_k$. Let $s_1\le\cdots\le s_n$ be the unit slopes of the lower convex hull of $(k,e_k)$. We call $s$ the projection profile. Write $h$ for binary entropy and define
\[
\Gamma(h(p),h(q))=h(p+q-2pq),\qquad 0\le p,q\le 1/2.
\]

A law $Y$ \textbf{admits an ordered flag} if in some linear coordinates the sequence $H(Y_i\mid Y_{<i})$ is nondecreasing. We allow the reference $(Y,J)$ to be a mixture of such laws, with the basis chosen separately for each $j$. More generally one may group the labels and order only the conditional increments averaged within each group, using one basis per group. Coordinates are invertible and linear. Translations are immaterial.

\begin{named}[{Theorem~1 (sharp profile comparison)}]
For independent $(X,T)$ and $(Y,J)$, with $X$ arbitrary and the reference ordered as above, put $v=H(Y\mid J)$. Then
\begin{equation*}
\boxed{\quad H(X+Y\mid T,J)\ \ge \min_{\substack{0\le u_i\le1\\\sum u_i=v}}\ \sum_{i=1}^n\Gamma(s_i,u_i).\quad} \tag{1}
\end{equation*}

For every nondecreasing $s\in[0,1]^n$ and every $v\in[0,n]$, the right side is the exact minimum over all inputs of this profile and all allowable references of this entropy. Independent product laws attain it. In particular for $n>0$ at the flat profile $s_i=1/2$ the exact answer is $n\Gamma(1/2,v/n)$.
\end{named}

Let $h(a)=1/2$ on the lower branch, $z=1-2a$, and set
\[
\beta=2h(2a(1-a))-1,\qquad C_*=1/\beta,\qquad
\lambda=\frac{z\,\operatorname{atanh}(z^2)}{\operatorname{atanh}z}.
\]

Numerically
\[
\begin{aligned}
C_*&\in(2.341517561675628859,\,2.341517561675628860),\\
\lambda&\in(0.526992218334338209,\,0.526992218334338210).
\end{aligned}
\]
Two exact scalar checks are in \texttt{code/\allowbreak{}exact/\allowbreak{}scalars/}.

\begin{named}[{Theorem~2 (two sharp constants for arbitrary inputs)}]
Minimize over independent references admitting ordered flags, including constant labels, and define
\[
D_\lambda(X\mid T)=\inf_{Y,J}\{H(X+Y\mid T,J)-(1-\lambda)h_X-\lambda H(Y\mid J)\}.
\]

Then for every $(X,T)$,
\begin{equation*}
\boxed{\beta A_T(X)\le D_\lambda(X\mid T)\le\lambda A_T(X).} \tag{2}
\end{equation*}

Both coefficients are optimal. The same bounds hold if one minimizes only over independent bits in arbitrary linear bases. Randomizing the choice of reference with an observed label simply averages the costs when each fiber is itself ordered. In particular, whenever each $X\mid T=t$ admits an ordered flag, taking the independent copy gives
\begin{equation*}
\boxed{A_T(X)\le C_* R_T(X).} \tag{3}
\end{equation*}
\end{named}

The constant $C_* = 2 C_{\mathrm{Bern}}$ (twice the constant $C_{\mathrm{Bern}} \approx 1.1707587808$ of \cite{ITC2026}, which treats coordinates in one fixed basis that are nearly independent given a latent variable, and whose Remark~2(3) leads to (3) when one fixed basis orders every fiber) is exact. Here the input $X$ is arbitrary, the ordered-flag bases can differ across labels, and the coordinates within each law can be dependent. For example, the conditional bits in a chosen triangular representation can depend on arbitrary earlier prefixes with increasing average conditional entropies.

\begin{named}[{Theorem~3 (exact reduction)}]
For every finite $c\ge0$, the following three assertions are equivalent.

\begin{enumerate}
\item $A(X)\le cR(X)$ for all single laws in all dimensions.
\item $A_T(X)\le cR_T(X)$ for all finite ensembles.
\item Every single law satisfying
\begin{equation*}
H(X)=n/2,\qquad H(QX)\ge\operatorname{rank}(Q)/2\quad\text{for all linear }Q
\tag{4}
\end{equation*}
satisfies $H(X+X')\ge (1+1/c)n/2$ for $c>0$. The division-free form is $n/2\le cR(X)$.
\end{enumerate}
\end{named}

The passage from single laws to ensembles (equivalence of 1 and 2) is already known. Uyar \cite[{Section~4}]{U2026} transfers a bound for one law to finite ensembles with a single shared subspace and the same constant, by the chain-power argument of \cite[{Lemma~2.2}]{U2026}, and the same shared-label amortization appears for penalty functionals in \cite[{Lemma~4.3}]{SY2026}. Our new structural content in Theorem~3 and Appendix~A is the exact-constant restriction to \textbf{balanced} single laws satisfying (4). Thus one can search for the worst law on the flat profile. Theorem~1 requires order on the reference. Condition (4) does not imply order. The difference is essential to the present proof.

For arbitrary ensembles, with no order hypothesis, common-subspace bounds whose constants are not claimed to be sharp are in \cite[{Corollary~5.5}]{ASSV2026}, \cite[{Section~4}]{U2026} and \cite[{Theorem~12.1.2}]{Vos2026b}. Whether $A(X)\le C_*R(X)$ holds for every law is Question~2 of \cite{ITC2026}. It remains open.

\section{Scalar geometry}

Fix $0<t<1$ and put $\psi_t(x)=\min_{0\le y\le1}(\Gamma(x,y)-ty)$. The following property is stronger than separate convexity alone.

\begin{named}[{Lemma~4}]
There are affine functions $l_y(x)=w(y)x+b(y)$ with nonincreasing slopes as $y$ increases, satisfying
\begin{equation*}
\psi_t(x)\le l_y(x)\le \Gamma(x,y)-ty\quad (0\le x,y\le1).
\tag{5}
\end{equation*}
\end{named}

In particular $\psi_t$ is concave.

\begin{proof}
Let $B(z)=h((1-z)/2)$, $g(z)=\operatorname{atanh}z$ and $K(z)=z/((1-z^2)g(z))$. For $x=B(z),y=B(w)$ in the open square, $\Gamma(x,y)=B(zw)$. Below the argument $w$ is a bias, distinct from the slope function $w(y)$. Put $r=zw$. Differentiation gives
\[
\Gamma_x=\frac{w g(r)}{g(z)},\quad
\Gamma_{xx}=\frac{(\ln 2) w g(r)}{z g(z)^2}(K(z)-K(r)),\quad
\Gamma_{xy}=-\frac{(\ln 2) g(r)(1+K(r))}{g(z)g(w)}.
\]

The reciprocal $1/K(z)=\int_0^1 (1-z^2)/(1-v^2z^2)\,dv$ strictly decreases. Hence the diagonal second derivatives are positive, giving the scalar convexity underlying Mrs. Gerber's lemma \cite{WZ1973}. Moreover
\[
1/K(zw)\le1/K(z)+1/K(w),
\]
since $1-z^2w^2\le (1-z^2)+(1-w^2)$ and the denominator on the left is larger than or equal to either denominator on the right. Therefore, writing $A=K(z), B_0=K(w), D=K(r)$,
\[
(A-D)(B_0-D)\le D^2<(1+D)^2.
\]

The Hessian determinant is strictly negative. (Jog and Anantharam \cite[{Lemma~2.1}]{JA} showed that each partial derivative strictly decreases along rays from the origin, which implies $x\Gamma_{xx}+y\Gamma_{xy}\le 0$ and its mirror image, hence weak concavity of $\psi_t$ and $\Gamma_{xx}\Gamma_{yy}\le \Gamma_{xy}^2$; see also \cite[{Section II}]{RR2026} for a short proof of the binary convexity. The short integral proof above gives the strict negative sign directly and produces the ordered family of affine supports $l_y$ required below.)

For each $0<y<1$, $\Gamma_y(x,y)$ decreases strictly from 1 to 0 in $x$. Let $u(y)$ be the point where it equals $t$. Then $u'=-\Gamma_{yy}/\Gamma_{xy}>0$. Take the tangent in $x$ at $u(y)$ to $\Gamma(x,y)-ty$. It has slope $w(y)=\Gamma_x(u(y),y)$ and
\[
w'(y)=\frac{\Gamma_{xy}^2-\Gamma_{xx}\Gamma_{yy}}{\Gamma_{xy}}<0,\qquad
\frac{d}{dy} l_y(x)=w'(y)(x-u(y)).
\]

The tangent is a lower bound by convexity. For fixed $x$ its minimum over $y$ occurs at $u(y)=x$, where its value is $\psi_t(x)$ by convexity in $y$, or at a limiting endpoint. For precision, $u(0+)=0$ since $\Gamma_y(x,0+)=0$ for fixed interior $x$, and $u(1-)=B(\sqrt t)$ since $\Gamma_y(x,1-)=z^2$. At $y\uparrow1$ the slope tends to zero and the line tends to $1-t$. At $x=0$ the limit as $y\downarrow0$ is zero since $0\le w(y)\le1$. These limits and the derivative sign give the first inequality in (5) also when there is no interior contact. Set $l_0(x)=x$ and $l_1(x)=1-t$. They preserve order and satisfy (5) directly. Taking the infimum over $y$ in (5) gives $\psi_t=\inf_y l_y$, hence concavity.
\end{proof}

\section{The profile comparison and common subspace}

The sequence $e_k$ has increments in $[0,1]$ by restricting or extending a minimizing row space by one dimension. Consequently the same holds for the hull slopes. Its endpoints are $0,h_X$. Linear objectives attain their minima on the hull at data points. Therefore
\begin{equation*}
A_T(X)=\min_k (2e_k+n-k-h_X)
=\sum_i\min(s_i,1-s_i). \tag{6}
\end{equation*}

Indeed the optimal prefix of slopes stops where $s_i$ crosses $1/2$, and one can stop at a vertex in case of ties.

For a single group of reference labels, expose coordinates in its chosen basis. Write $x_i=H(X_i\mid X_{<i},T)$ and $y_i=H(Y_i\mid Y_{<i},J)$ in that group. The sum chain rule, revealing both input prefixes, and two applications of separate convexity give
\[
H(X+Y\mid T,J)\ge\sum_i\Gamma(x_i,y_i).
\]

The input prefixes including their labels are independent, which justifies the two Jensen steps. Each prefix of $x$ has sum at least the corresponding prefix of $s$, with equality for the full length. As $w(y_i)$ decreases, summation by parts and (5) give
\begin{equation*}
\sum_i(\Gamma(x_i,y_i)-t y_i)
\ge\sum_i l_{y_i}(x_i)\ge\sum_i l_{y_i}(s_i)\ge\sum_i\psi_t(s_i).
\tag{7}
\end{equation*}

Averaging over groups leaves $s$ unchanged. The same inequality extends to $t=0,1$ by continuity. Maximizing $tv+\sum_i\psi_t(s_i)$ gives exactly the right side of (1). Indeed the constrained minimum is a convex function of $v$ by separate convexity and mixing feasible vectors. It is nondecreasing and 1-Lipschitz because every coordinate cost has derivative in $[0,1]$. Take a supporting slope $t$ at $v$ (including the one-sided slopes at the endpoints). Subtracting $tv$ now gives the unconstrained separable minimum.

For sharpness take independent input bits of entropies $s_i$. Every rank-$k$ map has $k$ independent pivot columns. Condition on all other bits to obtain entropy at least the sum of those $k$ entropies, hence at least the first $k$ slopes. The coordinate prefix attains equality. Use independent reference bits with entropies realizing the minimum in (1). They admit an ordered flag by permutation, and output entropies add. This proves Theorem~1.

For Theorem~2 choose $t=\lambda=\Gamma_y(1/2,1/2)$. The values of $\psi_\lambda$ at $0,1/2,1$ are $0,(1-\lambda+\beta)/2,1-\lambda$ respectively. The two chords give
\[
\psi_\lambda(x)\ge(1-\lambda)x+\beta\min(x,1-x).
\]

Apply (6) and (7). For the upper bound let $L$ minimize (6) and take $Y=U_L$. With $q=H(X\bmod L\mid T)$ and $p=\dim L-H(X\mid X\bmod L,T)$, one has $p,q\ge0$ and $p+q=A_T$. The tilted cost is $(1-\lambda)p+\lambda q\le\lambda A_T$ since $\lambda>1/2$.

The lower endpoint is attained by a bit of entropy $1/2$ against a copy. To see sharpness of the upper endpoint, take a bit of entropy $x\downarrow0$. Let $y_x$ minimize $\Gamma(x,y)-\lambda y$. For any fixed $\epsilon>0$, $\Gamma_y(x,\epsilon x)\to1$. Indeed if $h(p)=x$ and $h(q)=\epsilon x$ then $q/p\to\epsilon$ by $h(p)\sim p\log_2(1/p)$ and monotonicity (sandwich $q$ between $(\epsilon\pm\delta)p$). Thus $g((1-2p)(1-2q))/g(1-2q)\to1$. Convexity implies $y_x=o(x)$, so $x-\lambda y_x\le\psi_\lambda(x)\le x$. Since $A=x$ and the scalar infimum is attained by a bit, $D_\lambda/A\to\lambda$.

\textbf{A test with an explicit error term.} For any auxiliary $J$ on a copy $X'$ such that the conditional reference is ordered, (7) gives
\begin{equation*}
R(X)\ge\beta A(X)+ I(X+X';J)-\lambda I(X';J). \tag{8}
\end{equation*}

Here the pair $(X',J)$ is independent of $X$. This follows by writing the two conditional entropies as unconditional entropies minus mutual information. For instance a mixture of arbitrary invertible linear images of independent-bit products with a label of entropy $o(R)$ has $A\le(C_*+o(1))R$, with no common-basis assumption. If $J$ is the entire copy, the information loss can be large. Equation (8) by itself does not remove it.

\textbf{An unconditional form for approximate order.} Given any second input, any basis, and arbitrary nondecreasing $b_i\in[0,1]$, the right side of (7) remains valid after subtracting
\[
\sum_i\left((1-t)(b_i-y_i)_++t(y_i-b_i)_+\right)
\]
from its last expression. Indeed replace $y$ by $b$ in the scalar sum and use $0\le\Gamma_y\le1$. The infimum of this error over bases and $b$ therefore gives an explicit correction in (2) when testing against an unrestricted copy. For example a balanced law with some basis satisfying $\sum_i |y_i-1/2|\le n/8$ obeys $R/n\ge\beta/2-1/16>1/7$ by taking $b_i=1/2$, since the two signed deviations have equal total mass. This criterion does not follow from balance, as shown by the cubic-graph balanced laws of Section~5.1 (for all odd $m \ge 5$).

\section{Exact balance and encoding arbitrary labels}

Call (4) balance. For an ensemble, use conditional entropies throughout (4). Equivalently its profile is flat at $1/2$, or $A_T=n/2$ by (6). Appendix~A proves, using independent powers, linear projection and linear conditioning, that a bound for all balanced ensembles suffices for every ensemble. We complete the passage to \textbf{single} laws here.

\begin{named}[{Lemma~5}]
Every finite random label has the same distribution as a deterministic function of a balanced binary vector of some finite dimension.
\end{named}

\begin{proof}
On $00,01,10,11$ assign probabilities $1-2b-u,b,b,u$. At $u=0,b=a$ entropy is strictly below 1, because the two bits of entropy $1/2$ are dependent. At $u=0,b=1/4$ entropy is $3/2$. Choose a fixed $b_0>a$ close enough to $a$ that entropy is still below 1. For every sufficiently small $u>0$ some $b\in[b_0,1/4]$ gives entropy 1 by continuity. The probabilities for the three nonzero linear functionals to equal 1 are $b+u,b+u,2b$. All lie in $[a,1/2]$. Hence this law is balanced and the event $11$ has probability $u$.

Independent products of balanced laws are balanced by the projection and vertical kernel inequality (Appendix~A, \S{}A.2). To realize any probability $0<p<1$ use the union of $k$ independent events of probability $1-(1-p)^{1/k}$ for sufficiently large $k$. After discarding any zero-probability labels, realize an arbitrary finite label by independent such trials with successive probabilities equal to each remaining mass divided by the remaining total. Read off the first success, using the final label if all fail.
\end{proof}

\begin{proof}[Proof of Theorem~3]
The implications $2\Rightarrow1\Rightarrow3$ follow from the definitions and (6). For $3\Rightarrow2$ first take a balanced ensemble $(X,T)$ in dimension $n$. Generate its label from a balanced $B$ in dimension $d$ by Lemma~5. Given $B$ use $m$ independent draws from that conditional law of $X$ and set $W=(B,X_1,\ldots,X_m)$. It has entropy $(d+mn)/2$. For any subspace $L$ on this product, project it successively to the first remaining factor and take vertical kernels. This produces fixed factor subspaces $L_0,\ldots,L_m$ with total dimension $\dim L$. The chain rule, conditioning on earlier full inputs, gives
\[
H(W\bmod L)\ge H(B\bmod L_0)+\sum_{i=1}^m H(X\bmod L_i\mid T)
\ge (d+mn-\dim L)/2.
\]

Indeed a quotient determines the first quotient by the projected subspace, and given the first input the remaining uncertainty is precisely the quotient by the vertical kernel. The subspaces do not depend on $B$. Thus $W$ is balanced. Revealing $B,B'$ at the output shows $H(W+W')\le 2H(B)+mH(X+X'\mid T,T')$, so $R(W)\le H(B)+mR_T(X)$. Apply assertion 3, divide by $m$, and let $m\to\infty$. This proves the required bound on balanced ensembles. Appendix~A finishes the proof.
\end{proof}

\textbf{Consequences.} With $b_n$ the infimum of $H(X+X')/n$ under (4) for $n\ge1$, the exact unrestricted constant is $1/(2\inf_n b_n-1)$, interpreting a zero denominator as infinity. The product example gives $\inf_n b_n\le\Gamma(1/2,1/2)$. Write $C_{18}$ for the best covering exponent in Marton's conjecture over $\mathbb F_2$, that is, the infimum of the $C$ for which every nonempty finite $S\subset\mathbb F_2^n$ with $|S+S|\le K|S|$ is covered by $O(K^C)$ cosets of a subspace of size at most $|S|$ \cite{18a}. A uniform lower bound $b_n\ge 9/14$ gives $c=7/2$ and hence $C_{18}\le4.5$ by Section~5.2. A fixed positive improvement on $9/14$ is needed for a strict inequality by this route. The corresponding threshold for $C_{18}\le4$ is $2/3$. Neither lower bound is established here.

\section{Two exact obstructions}

\subsection{A single flag can lose nearly all the information}

For odd $m\ge3$, let $N=2^m$ and let $U$ be uniform in the field of order $N$. Using the classical almost-perfect-nonlinear and Walsh-spectrum properties of the Gold cubic map $u\mapsto u^3$ \cite{Gold1968,CCZ1998} (whose sum entropy $H(X+X')=19/4$ at $m=3$ also appears in \cite{Vos2026}), in any binary coordinates $X=(U,U^3)$ satisfies (4) and
\begin{equation*}
A(X)=m,\qquad R(X)=(m-1)(1-1/N),\qquad
\max_{\text{flags}}\sum_i\min(x_i,1-x_i)\le 2\log_2(3-2/N).
\tag{9}
\end{equation*}

Here $x_i$ are successive conditional entropies. For any bit, $\Gamma(x,x)-x\le\min(x,1-x)$. Thus even the best scalar self-XOR bound summed along a flag, or a convex combination of such bounds, cannot yield a finite universal coefficient. This obstruction does not apply to every Shannon inequality or to every multivariate use of binary convexity.

\begin{proof}
Write $W=\{u^2+u\}$. It is a hyperplane since the kernel is $\{0,1\}$. For $a\ne0$ the derivative $(u+a)^3+u^3$ takes each value of $a^3(1+W)$ twice. Distinct $a$ give all hyperplane directions exactly once. In fact cubing permutes the nonzero elements, and the stabilizer of $W$ acts freely on $W\setminus\{0\}$, so its order divides both $N-1$ and $N/2-1$. Since $\gcd(N-1, N-2) = 1$ (and $\gcd(N-1, N/2-1) = 1$), the stabilizer is trivial. Independently of the hyperplane count, the two-to-one derivative property implies that every nonzero difference comes from at most one unordered pair, giving the displayed $R$ by counting. Every nontrivial squared character bias is at most $2/N$. To see this, square the character sum and group terms by the first-coordinate difference $a$. For a nonzero second-coordinate character only $a=0$ and the unique direction annihilated by that character can contribute, each by at most $N$ in magnitude. A character on the first coordinate alone has mean zero.

For rank $k$ the collision probability of $QX$ is at most
\[
2^{-\min(k,m)}(1+2(2^j-1)/N),\qquad j=\min(k,2m-k).
\]
For $k\le m$ average the squared character biases on the quotient. For $k\ge m$ count at most two ordered pairs per nonzero kernel element plus the diagonal. The parenthesis is at most $2^{j/2}$ by $N\ge2(\sqrt N+1)$. The negative log collision bound gives $H(QX)\ge k/2$. At $k=m$ it gives $H(QX)\ge m-\log_2(3-2/N)$. Sum $1-x_i$ in the first half and $x_i$ thereafter to obtain (9).
\end{proof}

\subsection{Remark on the unit covering cost transfer}

For a nonempty set $S$ put $P=U_S$, $K=|S+S|/|S|$, and let $N(S)$ be the smallest number of cosets of one linear subspace of size at most $|S|$ covering $S$. Use the maximum-mass functional
\[
M(P)=\min_L\{\dim L-H(P)-2\log_2\max_x P(x+L)\}.
\]

This is the Kullback--Leibler subgroup functional $K(P)$ of Uyar \cite[{Section~1}]{U2026}, also used in Correia \cite[{equation (1.2)}]{Cor2026}. Always $M(P)\le A(P)$ since maximum-mass surprisal is at most entropy. Write $B=S\cap(x+L)$ for the heaviest slice. A maximal disjoint family $s+B$ with $s\in S$ has size at most $K|S|/|B|$ and its centers cover $S$ upon adding $L$. If needed partition $L$ into cosets of one fixed subspace $L'\le L$ of dimension $\lfloor\log_2|S|\rfloor$. With $q=\log_2(|S|/|B|)$ and $p=\log_2(|L|/|B|)$ both nonnegative, the cost exponent after the $K$ factor is at most $q+\max(p-q,0)\le p+q$. Minimization gives
\begin{equation*}
\log_2 N(S)\le 1+\log_2 K + M(P)\le 1+\log_2 K+A(P). \tag{10}
\end{equation*}

Also $R(P)\le\log_2 K$, so any universal bound $A(P)\le c R(P)$ yields $\log_2 N(S)\le 1 + (1+c)\log_2 K$, i.e. $N(S)\le 2 K^{1+c}$, giving the covering implication $C_{18}\le 1+c$ used in Section~4 (this standard slice-to-cover transfer follows the framework of Liao \cite[{Lemmas~9 and 11 and Claim 12}]{L2024} and the deduction of the covering exponent in Uyar \cite{U2026}).

\begin{named}[{Proposition~6 (Sharpness remark; cf. \cite{SY2026v3}, \cite{Jac2026}, \cite{Iqb2026b}, \cite{U2026})}]
Notice that Lemmas~7.4 and 7.5 of Song and Yue (version 3, \cite{SY2026v3}) already yield families whose covering and doubling parameters recover the limiting curve (11) below (taking $p=2^u, t'=2^b, u/b\to t$), and core-plus-halo lower-bound constructions at $t=1$ were given by Jacklinge12 \cite{Jac2026} and Iqbal \cite{Iqb2026b} (while \cite[{Remark~5.2}]{U2026} observes that the extra factor $K$ cannot be dropped from slice data alone). For completeness, we record the explicit one-parameter core-plus-halo sharpness family: for every fixed $t\in[0,1]$ there are sets with $K\to\infty$ for which
\begin{equation*}
\frac{(M(P),A(P),R(P),\log_2 N(S))}{\log_2 K}\longrightarrow (t,t,t,1+t).
\tag{11}
\end{equation*}
Thus replacing the coefficient of $\log K$ in (10) by any smaller fixed coefficient while preserving the slope on $M$ or $A$ fails. There is room for a different transfer in other ranges of the parameters.
\end{named}

\begin{proof}
Vary the density in the core-plus-halo construction of \cite{Jac2026,Iqb2026b}. Let $m\to\infty$, $D=2m^6$, $s=\lfloor\sqrt{t(\ln2)Dm/2}\rfloor$, $r=D/2-s$, and write $B_j(d)$ for a binary Hamming ball of radius $j$. Use
\[
S=(B_r(D)\times\{0\}^m)\cup B_m(D+m).
\]
The core has log size $D-tm+O(\log m)$, as does $B_{r+m}(D)$. Indeed $\log_2\binom Dk=Dh(k/D)+O(\log D)$ and the Taylor expansion at $1/2$ has quadratic loss $2(s/D)^2/\ln2$ with remainder $O((s/D)^4)$. When the radius exceeds $D/2$ the log size is $D+O(1)$. The halo has log size $O(m\log m)$ and exponentially small mass. Adding the last-coordinate cube to the core gives the lower bound on doubling. The upper bound follows from
\[
|S+S|\le2^D+2^m |B_{r+m}(D)|+|B_{2m}(D+m)|.
\]
Thus $\log_2 K=m+O(\log m)$. Every allowed kernel has a coordinate complement of dimension at least $(1+t)m-O(\log m)$, by selecting independent columns of a quotient. On the complement distinct halo points have distinct images. Take the smaller of the complement dimension and $2m$ and retain that many coordinate axes. At least half the points in their span lie in the halo by symmetry. Thus $\log_2 N(S)\ge(1+t)m-O(\log m)$. The core subspace trial gives $A(P)\le tm+O(\log m)$ because the quotient entropy is $o(1)$. Equation (10) squeezes both costs and the cover count.

For $R$, condition on both inputs lying in the core. The XOR of independent uniform core points is permutation invariant in the first $D$ positions. If the input weights are $i,j$ and the sum weight is $W$, hypergeometric overlap gives conditional mean $D/2-2(i-D/2)(j-D/2)/D$ and variance $O(D)$. The probability of $|i-D/2|>C\sqrt{Dm}$ is exponentially small in $m$ for sufficiently large fixed $C$, by the binomial tail bound divided by the core density. Thus $\mathbb E(W-D/2)^2=O(D+m^2)$. Since $1-h(u)\le4(u-1/2)^2$ (expand $1-h((1-z)/2)$ as a positive series in $z^2$ with coefficients summing to one), $\mathbb E\log_2\binom DW\ge D-O(\log D)$. The full output entropy is at least this up to $o(1)$ by conditioning, and at most $D+o(1)$ by the negligible outside mass. Subtracting $H(P)$ proves (11).
\end{proof}

\section{Search, checks and remaining question}

We first used continuous weights to look for violations of the proposed self-sum constant. In dimensions 3 through 7 this search ran 930 constrained optimizations from ten families, reevaluating each reported candidate on all quotient row spaces, including 29,212 in dimension 7. The best reported ratios agreed with $C_*$ within floating precision. A separate scan in dimensions 3 through 30 made 74,998 trials, including 4,004 noisy-code upper estimates. It covered affine subspace pairs, flags, Hamming laws, sparse sets, product mixtures, random linear codes and Reed--Muller examples. Its highest evaluated score was about 2.33530. A finite noisy-code estimate bounds only the sampled law. Neither search certifies a global upper bound.

Appendix~B proves $R_T\ge(\beta-O(\log n/n))A_T$ uniformly for conditionally permutation-invariant laws in a shared coordinate system, including vanishing growth. The search programs and their data are in \texttt{code/\allowbreak{}discovery/}.

Two exact arithmetic routes per witness check the scalar brackets and verify the finite-field hypotheses and rational flag upper bounds underlying (9) at $m=5,7$ (the Python scripts do not directly evaluate $R$, $A$, or Shannon entropies). The eight Lean roots cover the determinant algebra, Abel comparison, profile bound from affine supports, chord and averaging steps, rank-envelope identity, flag estimate and combined finite comparison. The calculus, entropy chain rule, existence of the supports, coding argument, exchangeable theorem, finite-field construction and covering proofs are handwritten. The Lean proofs do not establish any bound on the covering exponent in Marton's conjecture.

For the single-law approach, the remaining question is whether the self-sum of every law (4) has entropy at least $9n/14$, or even $n\Gamma(1/2,1/2)$. For example, by (8) a sufficient condition for the first target is an ordered refinement satisfying $\lambda I(X';J)-I(X+X';J)\le(\beta/2-1/7)n$. The cubic graphs explain why the information omitted by conditioning cannot simply be discarded.

\section*{Related work}

The polynomial Freiman--Ruzsa theorem is due to Gowers, Green, Manners and Tao \cite{GGMT2025}. The constants catalog \cite{18a} gives the range $[2,4.96771739]$ for the covering exponent, with the upper bound of Du \cite{Du2027}. Outside the catalog, Song and Yue \cite{SY2026v3} give the upper bound $4.864$. These external upper bounds were not audited here. The certificates in \cite{AST2026} give $A(X)\le4.8413974769\,R(X)$ for every single law in the present normalization, since their constant $2.42069873845$ multiplies $R$ in a bound on $A/2$. Park \cite{Park2026} constructs common quotients for weighted families. Cohen and Zakharov \cite[{equations (2.5) and (2.6)}]{CZ2025} give the quotient identity and the submodularity related to Appendix~A. Projection entropies related to Theorem~1 occur in Samorodnitsky \cite{Sam2015}.

\section*{Verification and disclosure}

The module \texttt{lean/\allowbreak{}Profile.lean} verifies eight statements about real numbers and finite arrays: the algebraic backbone of the profile comparison. The calculus, the entropy chain rule, the balanced-law reduction, the finite-field construction, the covering proofs and both appendices are conventional written proofs, not Lean proofs. The Python programs in \texttt{code/} check the scalar brackets and the finite-field data in exact arithmetic.

AI systems contributed to the mathematics, writing, verification programs and Lean proofs. The author directed the work and takes responsibility for it. The manuscript awaits independent human review. Code is licensed under MIT, data and documentation under CC BY 4.0. All rights are reserved on the manuscript.

\appendix
\section{Reduction to exactly balanced conditional laws}

This appendix gives a reduction for the entropy functional using linear maps, conditioning, and concentration on tensor powers. The coding argument uses a finite-dimensional real Hilbert space in one of its two directions. No coding theorem is assumed.

\subsection{Statement}

Let $G=\mathbb F_2^d$ and let $(X,T)$ be a finite joint law with $X\in G$. Think of $T$ as a label specifying a member of an ensemble. Use independent copies $(X,T),(X',T')$. Write
\[
h=H(X\mid T),\qquad R_T=H(X+X'\mid T,T')-h,
\]
\[
A_T=\min_{L\le G}\{2H(X\bmod L\mid T)+\dim L-h\}.
\]

All logarithms are base two. For a row space $V\le G^*$, let $Y_V=X|_V\in V^*$ denote evaluation on every row, and put
\[
f(V)=\dim V-2H(Y_V\mid T),\quad F=\max_V f(V),\quad E=G^*.
\]

Thus $A_T=d-h-F$. Call the law \textbf{dense} if $F=0$, \textbf{diffuse} if $F=f(E)$, and \textbf{balanced} if both hold. Balance means exactly that $h=d/2$ and every rank-$r$ projection has conditional entropy at least $r/2$. The condition uses the same projection for every label.

\begin{named}[{Theorem}]
For any fixed finite $c\ge0$, the following statements are equivalent.

\begin{enumerate}
\item Every balanced ensemble satisfies $d/2\le cR_T$.
\item Every finite ensemble satisfies $A_T\le cR_T$.
\end{enumerate}
\end{named}

Consequently the sharp constant for the ensemble inequality is unchanged by restricting to exact balance. In particular, proving statement 1 suffices for the single-law inequality. Section~4 of the main text then eliminates the label without changing the optimal constant.

\subsection{Splits and removal of small imbalances}

Entropy submodularity gives supermodularity of $f$. Indeed the two evaluations on $V,W$ together determine the evaluation on $V+W$, and each determines the evaluation on $V\cap W$. Largest maximizers exist on every interval of the lattice. On intervals $[0,U]$ they are nested as $U$ increases, by applying supermodularity to the two maximizers and using feasibility of their intersection and sum. The same argument gives nesting on $[U,E]$.

Split at $V$, first keeping $Y_V$, then taking the residual variable on $V^\perp$ with label $(T,Y_V)$. We use a fixed linear section to subtract the known component. The two entropy functions on the pieces give the restriction of $f$ below $V$ and the function $W/V\mapsto f(W)-f(V)$ above $V$, respectively. Their $R$'s sum to at most the original $R_T$. This follows from the entropy chain rule for the sum and further conditioning on both projected summands in the residual term. Note also that $R_T\ge 0$ directly by conditioning $H(X+X'\mid T,T')$ on $X'$. At a maximizer $V$, the first piece is diffuse and the second is dense, and their $A$'s sum to $A_T$ exactly.

For independent products, both $R$ and $A$ add. To check the latter, project a candidate kernel to the first factor, calling the image $H$ and its vertical kernel $K$. The quotient entropy, given the labels, is at least the first quotient entropy modulo $H$ plus the second quotient entropy modulo $K$, by further conditioning on the first variable. Kernel dimensions add, and product kernels give equality at the minimum. In particular density and diffuseness each persist under independent powers.

Here is a quantitative consequence of statement 1 for arbitrary laws. Define
\[
b=2F-f(E)=d-2A_T\ge0.
\]

Repeatedly split off a nonzero row space maximizing $s=f(V)/\dim V$, using the residual law for the next step. The slopes $s_i$ are nonincreasing because $f(W)-f(V)\le s(\dim W-\dim V)$ for $W\supseteq V$. For each projected block of dimension $r_i$, its own function $f_i$ satisfies $f_i(W)\le s_i\dim W$, with equality on the whole block. The sum of the positive $s_i r_i$ is a prefix value of the original $f$ and is at most $F$. The signed sum is $f(E)$, so
\[
\sum_i |s_i|r_i\le b.
\]

In block $i$, introduce an independent selector into the label. With probability $p_i=|s_i|/(1+|s_i|)$ replace the law by the uniform law if $s_i>0$, or by a point mass if $s_i<0$. The new function is the average of $f_i$ and the compensating function $-\operatorname{sgn}(s_i)\dim W$ with these weights. The resulting block is exactly balanced. Its new $R$ is at most $R_i+2p_i r_i$, since $R$ is an average of pairwise entropy distances in $[0,r_i]$, and the replacement affects at most a fraction $2p_i$ of pairs. Statement 1, summed over blocks, therefore implies
\begin{equation*}
\boxed{d/2\le c(R_T+2b).} \tag{A.1}
\end{equation*}

For any prescribed $\varepsilon>0$ (choosing fixed $L,\eta,\delta$ sufficiently sharp and then $N$ large, as taken in Section~A.6), the rest of the proof constructs laws with $b\le \varepsilon N + O(1)$ and dimension $2NA_T+O(1)$ from $N$ copies of either a dense or a diffuse law. In these constructions $R\le NR_T$.

\subsection{Avoiding short sums of likely shifts}

In this section $X,T$ denote the product of $N$ copies of a fixed finite law. We use $D=Nd$ and $E=(\mathbb F_2^D)^*$. The notation $H(X,T)$ includes all $N$ coordinates. Fix a positive integer $L$, a threshold $0<\delta<1$ and a margin $\eta>0$. All estimates hold uniformly in the row space $V$ for sufficiently large $N$. A short sum means a sum of at most $L$ terms, including the empty sum.

\subsubsection{Shifts of a quotient law}

Write $Y=Y_V$, and let $p$ be the joint law of $(Y,T)$. A shift $a\in V^*$ is good if
\[
\sum_{y,t}\min(p(y,t),p(y+a,t))\ge\delta.
\]

If $\dim V-H(Y\mid T)\ge\eta N$, some $v\in V^*$ lies outside all short sums of good shifts.

\begin{proof}
Put $q=\lceil N^{2/3}\rceil$. In the output space of pairs $(Y,T)$, allow one move to add the image under evaluation of a vector supported on one input coordinate and to change that coordinate's label arbitrarily. The resulting graph distance is translation invariant in $Y$. Each ball of radius $q$ has size at most
\[
\sum_{j=0}^q \binom Nj(2^d |\mathcal T|)^j=2^{o(N)},
\]
where $\mathcal T$ is the one-copy label alphabet. The set $B$ of pairs with surprisal at most $H(Y,T)+\eta N/4$ has probability bounded below by a fixed positive constant by Markov's inequality, since $H(Y,T)\le N(d+\log|\mathcal T|)$. Its size is at most $2^{H(Y,T)+\eta N/4}$. Define
\[
g(y,t)=\max(0,1-\operatorname{dist}((y,t),B)/q).
\]

For each translate $g_z(y,t)=g(y+z,t)$, the variance under $p$ is at most $N/q^2$ by the independent-coordinate variance bound, since changing a single input changes the value by at most $1/q$. This bound also follows directly by summing the variances of the Doob martingale differences. The means of $g_z$ and $g_{z+a}$ differ by at most $2\sqrt N/(q\sqrt\delta)$ for good $a$, by comparison with the normalized common part of the two laws and Cauchy--Schwarz. Thus every short sum $z$ has $\mathbb E g_z$ bounded below by a positive constant.

Restrict to labels with $\Pr[T=t]\le 2^{-H(T)+\eta N/4}$, losing $o(1)$ in each expectation by the weak law for the iid label surprisal. Summing over all shifts and using the neighborhood size bound shows that the number of short sums is at most
\[
2^{H(Y,T)+\eta N/4+o(N)}2^{-H(T)+\eta N/4}=2^{H(Y\mid T)+\eta N/2+o(N)}.
\]

This is strictly less than $2^{\dim V}$ for large $N$.
\end{proof}

\subsubsection{Shifts of a conditional Fourier law}

A class $a\in E/V$ is good if a representative, also denoted $a$, satisfies
\[
\mathbb E\left|\mathbb E[(-1)^{a(X)}\mid T,Y_V]\right|\ge\delta.
\]

This does not depend on the representative. If $H(X\mid T,Y_V)\ge\eta N$, some class in $E/V$ lies outside all short sums of good classes.

\begin{proof}
Work in the tensor product of $N$ copies of the real coordinate space with orthonormal basis indexed by one-copy pairs $(x_i,t_i)$. Its one-copy dimension is $M=2^d|\mathcal T|$. Put
\[
\psi=\sum_{x,t}\sqrt{\Pr[X=x,T=t]}\,e_{x,t},\qquad
D_a e_{x,t}=(-1)^{a(x)}e_{x,t}.
\]

The unit vector $\psi$ is a product. For each pair $j=(y,t)$ of positive probability $p_j=\Pr[Y_V=y,T=t]$, let $u_j$ be the normalized restriction of $\psi$ to that pair. Thus $\psi=\sum_j\sqrt{p_j}u_j$. The vectors are orthonormal, and goodness is precisely
\[
\sum_j p_j|\langle u_j,D_a u_j\rangle|\ge\delta.
\]

Let $B$ be the span of those $u_j$ with $-\log p_j\le H(Y_V,T)+\eta N/4$. As above, the squared projection of $\psi$ onto $B$ is bounded below by a positive constant. Define $B_i$ to be the span of all images of $B$ under linear operators supported on at most $i$ tensor factors, including the identity. Let $P_i$ denote the orthogonal projection onto $B_i$. With $q=\lceil N^{2/3}\rceil$, put
\[
Q=q^{-1}\sum_{i=0}^{q-1}P_i,\qquad Q_z=D_z Q D_z.
\]

These positive contractions satisfy
\[
\operatorname{rank} Q\le 2^{H(Y_V,T)+\eta N/4}\sum_{j=0}^q \binom Nj M^{2j}=2^{H(Y_V,T)+\eta N/4+o(N)}.
\]

Every $B_i$ is invariant under each $D_v$ with $v\in V$, and under arbitrary sign changes determined by one label coordinate. Indeed these are product orthogonal maps preserving $B$, and conjugation preserves operator support. Therefore each $Q_z$ preserves the joint eigenspaces indexed by $(Y_V,T)$, and $Q_z$ depends only on $z\bmod V$.

For clarity we prove the needed variance estimate. If $R_i$ projects the $i$-th tensor factor onto its one-copy product vector, the commuting projections satisfy $I-\psi\psi^*\le\sum_i (I-R_i)$. Any single-factor contraction $C$ and its adjoint send $B_j$ into $B_{j+1}$. Hence in the orthogonal layers $B_0,B_1\ominus B_0,\ldots,B_{q-1}\ominus B_{q-2}, B_{q-1}^\perp$, the matrix of $C$ is block tridiagonal. The eigenvalues of $Q$ on consecutive layers differ by $1/q$. Each of the two off-diagonal strips of $C$ has norm at most one, because its input and output blocks are pairwise orthogonal. It follows that $\|[Q,C]\|\le 2/q$, and the same holds for $Q_z$ by conjugation. Writing $m_z=\langle\psi,Q_z\psi\rangle$ gives
\[
\|(Q_z-m_z I)\psi\|^2\le\sum_i\|(I-R_i)Q_z\psi\|^2\le 4N/q^2.
\]

The left side is $\sum_j p_j\|(Q_z-m_z I)u_j\|^2$ by the eigenspace observation. For each $j$, expand $(m_z-m_{z+a})\langle u_j,D_a u_j\rangle$ by inserting $Q_zD_a=D_aQ_{z+a}$. Its absolute value is at most
\[
\|(Q_z-m_z I)u_j\|+\|(Q_{z+a}-m_{z+a} I)u_j\|.
\]

Averaging and applying Cauchy--Schwarz shows that for good $a$, $|m_z-m_{z+a}|\le 4\sqrt N/(q\delta)$. Hence $m_z$ is bounded below by a positive constant on all short sums.

Let $\widetilde\psi$ be the restriction to those pairs $(x,t)$ with probability at most $2^{-H(X,T)+\eta N/4}$. The weak law gives $\|\psi-\widetilde\psi\|=o(1)$, so each of the preceding lower bounds persists for $\langle\widetilde\psi,Q_z\widetilde\psi\rangle$. Averaging this quantity over $E/V$ equals averaging over $E$. Orthogonality of binary characters kills all off-diagonal terms with distinct $x$, while the label invariance of $Q$ kills those with distinct $t$. The average is thus at most $2^{-H(X,T)+\eta N/4}\operatorname{tr}(Q)$. By the rank bound this is at most
\[
2^{-H(X\mid T,Y_V)+\eta N/2+o(N)}=o(1).
\]

All classes cannot be short sums.
\end{proof}

\subsection{Coding diffuse laws by projecting}

Return to one-copy notation $d,h,A_T,R_T$, and use $N$ independent copies for the construction. The initial law is diffuse, so $A_T=h$, $h\le d/2$. On the product define $f$ as above, with the product label. Start at $U=E$, writing
\[
M(U)=\max_{V\le U} f(V),\qquad M(E)=N(d-2h).
\]

Delete hyperplanes one at a time until $\dim U=\lceil 2Nh\rceil$. If $M(U)<\eta N$, all remaining choices can be arbitrary by monotonicity. Otherwise let $V$ be the largest maximizer below $U$. We have $\dim V-H(Y_V\mid T^N)\ge\eta N$. Use Section~A.3.1 to choose a functional $v\in V^*$ outside the short sums, extend it to $U$, and replace $U$ by its kernel $U'$.

The new largest maximizer $W$ lies in $V\cap U'$. Write $l=\dim V-\dim W\ge1$. If $l\le L$, the annihilator $D_0\le V^*$ of $W$ contains $v$, and its good shifts span a proper subspace $D_1<D_0$. Otherwise $v$ would be a sum of at most $l$ good shifts. We can recover $Y_V\bmod D_1$ from $Y_W,T^N$ with error at most $2^L\delta$, by choosing a highest-probability individual lift of the observation and reporting its coset. Indeed, a wrong coset implies a shift $a\in D_0\setminus D_1$ satisfying $p(y+a,t)\ge p(y,t)$ at the realized pair $(y,t)$. For fixed $a$ the probability of this is at most its overlap, less than $\delta$.

Choose $2^L\delta<1/2$ and write $e_1=h_2(2^L\delta)+L2^L\delta$, where $h_2$ denotes binary entropy. Recording the error bit and, only upon error, at most $L$ bits for the correct coset gives conditional entropy at most $e_1$. Also
\[
H(Y_V\mid Y_V\bmod D_1,T^N)\le \dim D_1/2
\]
by comparing $f(V)$ to its value on the annihilator of $D_1$. Thus $H(Y_V\mid Y_W,T^N)\le(l-1)/2+e_1$, and
\[
M(U')\le M(U)-1+2e_1.
\]

Steps with $l>L$ occur at most $Nd/L$ times by nesting, and $M$ never increases. Since the number of steps is $\lfloor N(d-2h)\rfloor$, the final $M$ is bounded by $\eta N+1+2e_1Nd+Nd/L$. The projected law on $U^*$ has dimension $\lceil 2Nh\rceil$ and its full-space $f(U)\ge0$ since entropy cannot increase by projection. Hence $b\le 2M(U)$. By the split inequality its $R$ is at most $NR_T$.

\subsection{Coding dense laws by conditioning}

Now the one-copy law is dense, so $A_T=d-h$, $h\ge d/2$. Start at $U=0$ in the product row space and define
\[
M(U)=\max_{V\ge U} f(V),\qquad M(0)=0,\qquad f(E)=-N(2h-d).
\]

Grow $U$ one row at a time until $\dim U=\lfloor N(2h-d)\rfloor$. If $M(U)-f(E)<\eta N$, the remaining choices can be arbitrary. Otherwise let $V$ be the largest maximizer above $U$. Then
\[
2H(X^N\mid T^N,Y_V)-\operatorname{codim}V=f(V)-f(E)\ge\eta N,
\]
so the conditional entropy is at least $\eta N$ since it is at most $\operatorname{codim}V$. By Section~A.3.2 choose a row $v$ whose class modulo $V$ is outside the short sums, and put $U'=U+\langle v\rangle$.

The new largest maximizer $W$ contains $V+\langle v\rangle$. If $l=\dim W-\dim V\le L$, good classes in $W/V$ span a proper subspace. Lift a hyperplane containing this span to $B$ with $V\le B<W$, and choose $a\in W\setminus B$. Every class in $a+B$ modulo $V$ has mean absolute conditional Fourier coefficient below $\delta$. Fourier inversion on the $l-1$ added bits gives
\[
\mathbb E\left|\mathbb E[(-1)^{a(X^N)}\mid T^N,Y_B]\right|\le 2^{l-1}\delta.
\]

Indeed, given $T^N,Y_V$, write each indicator for the $l-1$ bits as $2^{-(l-1)}$ times the signed sum of their characters. Multiply by the character of $a$, apply the triangle inequality, and sum over the bit values. By the chord bound $h_2((1+x)/2)\ge 1-|x|$, the extra bit has conditional entropy at least $1-e_2$, where $e_2=2^{L-1}\delta$. Maximality of $f(V)$ gives $H(Y_B\mid Y_V,T^N)\ge(l-1)/2$, so again
\[
M(U')\le M(U)-1+2e_2.
\]

By nesting, steps with $l>L$ occur at most $Nd/L$ times. The final value satisfies $M(U)-f(E)\le\eta N+1+2e_2Nd+Nd/L$.

Keep the residual variable in $U^\perp$, adjoining $Y_U$ to its label. Its dimension is $\lceil 2N(d-h)\rceil$. Its imbalance is
\[
b=2M(U)-f(E)-f(U)\le 2(M(U)-f(E)),
\]
because $f(U)\ge-\dim U\ge f(E)$. Its $R$ is at most $NR_T$ by the split inequality.

\subsection{Conclusion}

For either input type apply (A.1) to the coded law, divide by $N$, and let $N$ tend to infinity with $L,\eta,\delta$ fixed. Then let $\delta\downarrow0$, $L\to\infty$, and $\eta\downarrow0$. This proves $A_T\le cR_T$ for dense and diffuse inputs. The maximizing split of Section~A.2 gives it for all inputs. The converse follows from $A_T=d/2$ at balance. This proves the theorem, including zero-dimensional and zero-growth cases without division by an entropy growth.

\section{Exchangeable laws without the logarithmic error}

This appendix is self-contained. Its functionals $A$ and $R$ are those of Section~1 without labels.

\subsection{Statement}

Write $G=\mathbb F_2^n$, let $X'$ be an independent copy of $X$, and use bits. Define
\[
A(X)=\min_{L\le G}\{2H(X\bmod L)+\dim L-H(X)\},\qquad
R(X)=H(X+X')-H(X).
\]
Let $h$ be binary entropy, $a=h^{-1}(1/2)$ on the lower branch, and $\beta=2h(2a(1-a))-1=1/C_*$. An exchangeable law is invariant under every permutation of coordinates. Arbitrary laws on the Hamming weight are allowed.

\textbf{Prior work and contribution.} The Information Theory Collaboration \cite{ITC2026} established the sharp asymptotic constant $C_{\mathrm{Bern}} = C_*/2 \approx 1.1707587808$ via the bound $A(X)/2 \le C_{\mathrm{Bern}} R(X) + 3(C_{\mathrm{Bern}} + 1/2)\log_2(n+1)$ (Theorem~4), showed that one of the same four subspaces is always nearest (Theorem~2(3)), noted in their Remark~3 that this bound is silent in the vanishing-growth regime $R(X)=O(\log n)$, and asked in Question~1 whether the additive logarithmic term can be dropped. Theorem~B.1 gives a near-answer to Question~1---removing the additive $\log n$ error uniformly down to arbitrarily small entropy growth at the cost of only a multiplicative $1 - O(\log n / n)$ factor in the middle regime---and extends the result to a common subspace for arbitrary conditional mixtures.

\begin{named}[{Theorem~B.1 (exchangeable laws)}]
Uniformly over exchangeable $X$ as $n\to\infty$,
\[
R(X)\ \ge\ (\beta-O(\log n/n)) A(X).
\]
Consequently the supremum of $A/R$ over these laws with $R>0$ tends to $C_*$. This includes laws with arbitrarily small entropy growth. The result holds after any invertible affine change of coordinates. Section~B.7 proves a common-subspace extension for families of conditional laws.
\end{named}

The proof has three ingredients. Counting types suffices away from both entropy endpoints. Near full entropy, two matchings span the parity kernel. Near zero entropy, a sum almost determines its two summands in entropy units, after quotienting by the all-ones vector.

\subsection{Binary facts}

Put $\Gamma(h(u),h(v))=h(u+v-2uv)$ and $F(x)=\Gamma(x,x)$ for $0\le u,v\le 1/2$. The separate convexity of $\Gamma$ is the binary Mrs. Gerber inequality of Wyner and Ziv \cite{WZ1973}. For completeness, fixing $b=1-2v$ and writing $z=1-2u$, the derivative in the first entropy variable is $b\,\mathrm{atanh}(bz)/\mathrm{atanh}(z)$. The ratio of the derivatives of numerator and denominator in $\mathrm{atanh}(bz)/\mathrm{atanh}(z)$ equals $b(1-z^2)/(1-b^2z^2)$, decreasing in $z$. The original ratio is its weighted average from $0$ to $z$ with positive weight $1/(1-z^2)$, hence decreasing in $z$ as well. The first entropy variable decreases with $z$.

Similarly, $F'(x)=2z\,\mathrm{atanh}(z^2)/\mathrm{atanh}(z)$ increases in $z$, since $2z$ and $\mathrm{atanh}(z^2)/\mathrm{atanh}(z)$ are positive and increasing on $(0,1)$. For the quotient, the ratio of derivatives is $2z/(1+z^2)$. Thus $F$ is strictly concave (cf. \cite[{Lemma~2.2}]{JA}). Continuity handles the endpoints. Chords at $0,1/2,1$ give
\[
F(x)-x\ge\beta\min(x,1-x).
\]
Here $0<\beta<1/2$. In fact $a<1/9$ follows from $9^6>2^{19}$, and $h(2a(1-a))<h(1/5)<3/4$ follows from $5^{20}<2^{47}$.

For a bit $B$ with side information $V$ and an independent copy $(B',V')$, conditioning and separate convexity give
\[
H(B+B'\mid V,V')\ge F(H(B\mid V)).
\]

\subsection{Away from the endpoints}

Write $W=|X|$ for Hamming weight, $D=\log_2(n+1)$, $x=\mathbb E h(W/n)$. For each $w$, $\log_2\binom nw$ lies between $nh(w/n)-D$ and $nh(w/n)$ by the mode bound for $\operatorname{Bin}(n,w/n)$. Hence $|H(X)-nx|\le D$.

Condition on $W=w,W'=w'$. Compare the pair of independent uniform shells with the pair of independent Bernoulli product laws of biases $w/n,w'/n$. Their relative entropy is at most $2D$. Addition cannot increase this divergence. The sum has the same coordinate marginals as its product comparator, so the output divergence is exactly the difference of their entropies. Deterministic comparators cause no issue since the output then agrees with them. Separate convexity now yields
\[
H(X+X')\ge nF(x)-2D,\quad
R(X)\ge\beta n\min(x,1-x)-3D.
\]
Let $M_0=\min(H(X),n-H(X))$. Testing $L=0,G$ gives $A\le M_0$, and $M_0\le n\min(x,1-x)+D$. Suppose $M_0>D^2$. For $1/4\le x\le 3/4$ we have $M_0\ge n/4-D$, so
\[
R(X)\ge\left(\beta-\frac{(3+\beta)D}{n/4-D}\right)M_0
\]
for large $n$. Outside this interval strict concavity and the chords from the endpoints to $1/4$ and $3/4$ improve the binary lower bound to
\[
F(x)-x\ge(\beta+\eta)\min(x,1-x),\qquad
\eta=4\min(F(1/4)-1/4,F(3/4)-3/4)-\beta>0.
\]
Then $R(X)\ge(\beta+\eta)M_0-(3+\beta+\eta)D\ge\beta M_0$ for large $n$. Thus in this regime the stated multiplicative error is uniform, and the only possible loss is at entropy of order $n$.

\subsection{Near full entropy}

Assume $n-H(X)\le D^2$. Let $P$ be the parity of $X$, $E=\ker P$ where parity is viewed as a linear functional, $u=H(P)$, and $T=n-1-H(X\mid P)$. Testing $L=E,G$ gives $A(X)\le T+\min(u,1-u)$.

For $m\le k=\lfloor n/2\rfloor$, let $V_m$ be the span of $e_i+e_j$ over a matching of $m$ disjoint pairs. With independent uniform noise on this space define
\[
f(m)=H(X+U_{V_m})-H(X)=H(X+U_{V_m}\mid P)-H(X\mid P).
\]
Exchangeability makes this independent of the choice of matching. The entropy gain from adding a fresh independent noise $Z$ to $Y$ is $I(Z;Y+Z)$, which decreases if independent noise is first added to $Y$, by data processing. Applying this to disjoint edges shows that $f(0)=0$ and its successive differences decrease. The same inequality gives subadditivity for two independent uniform subspace noises, even when their subspaces overlap. Two matchings of size $k$ can span $E$ together. Take alternating edges of a path on $n$ vertices, adding the endpoint edge to the smaller matching for even $n$. Their independent noises sum to the uniform law on $E$, with entropy gain $T$. Thus
\[
f(m)\ge (m/k) f(k)\ge mT/(2k).
\]

Given $W'=w$, the second summand can be generated by randomly permuting a template with $m=\min(w,n-w)$ disjoint pairs, each independently set to $01$ or $10$ with equal probabilities. Fill unused positions with the majority bit. The law is uniform on the shell by permutation invariance. Conditional on the permutation and $w$ this is a translate of $U_{V_m}$. Conditioning the sum first on its parity and then further on $P,W'$ and the permutation gives
\[
R(X)\ge F(u)-u+\mathbb E f(\min(W',n-W')).
\]
Indeed the extra conditioning reveals both input parities, and the conditional entropy of the remaining sum averaged over $P$ is $H(X\mid P)+f(m)$.

Since $nx\ge H(X)-D$, we have $x\to1$ uniformly in this regime. The continuous function $h$ has unique maximum at $1/2$, so $\mathbb E|W'/n-1/2|\to0$. Thus $\mathbb E m/(2k)=1/2-o(1)>\beta$ for large $n$, proving even $R\ge\beta A$ here.

\subsection{Near zero entropy}

Assume $H(X)\le D^2$. Set $Y=X\bmod\langle\mathbf 1\rangle$, where $\mathbf 1$ is the all-ones vector, and $z=H(X\mid Y)$. Testing $L=0,\langle\mathbf1\rangle$ gives $A(X)\le H(Y)+\min(z,1-z)$. Choosing a linear complement identifies the missing coordinate with a bit. Conditioning this coordinate of the sum further on both input quotients gives
\[
R(X)\ge R(Y)+F(z)-z.
\]
We show $H(Y,Y'\mid Y+Y')=o(H(Y))$ uniformly, sufficient since $R(Y)=H(Y)-H(Y,Y'\mid Y+Y')$. If $Y$ is constant the conditional entropy is zero.

Represent a class by its smaller subset $B\subseteq[n]$, choosing fairly and independently in a tie. Write $K=|B|$ and $r=\Pr(K>0)$. Conditional on $K$, the representative is uniform on its shell. The number $g_j$ of classes of size $j$ is $\binom nj$, halved for $j=n/2$. Let $M=\mathbb E\log_2 g_K\le H(Y)\le D^2$. For all sufficiently large $n$,
\[
M\ge r\log_2 n,\qquad
\mathbb E K\le 2M.
\]
Indeed $\log_2\binom nj\ge j\log_2(n/j)$ and $g_j\ge n$ for positive $j$. The possible subtraction of one bit at $j=n/2$ respects both bounds. We may assume $r>0$.

Write $S=Y+Y'$ and $K'=|B'|$. The collision event $C=\{S=0,\ K+K'>0\}$ has probability at most $r^2/n$ by conditional uniformity. Given $S$ and the indicator of $C$, one knows whether either input is nonzero. If either is nonzero, two bits specify which inputs are nonzero, followed by their positive sizes. Hence
\[
H(K,K'\mid S)\le h(\Pr C)+4r+2rH(K\mid K>0)=o(M).
\]
For the last term compare to a geometric law of the same conditional mean, obtaining $H(K\mid K>0)\le\log_2(2eM/r)$, and use $M/r\ge\log_2 n$. For the collision term, $h(\Pr C)\le(r^2/n)\log_2(en/r^2)=o(r)$ uniformly since $r\log_2(1/r)$ is bounded. These estimates are uniform even for extremely small $r$.

Given $K,K',S$, at most one bit when $K+K'>0$ identifies $B\triangle B'$ from its complement. If this difference has size $s$, then $J=|B\cap B'|=(K+K'-s)/2$. The number of ordered pairs of representatives is bounded by
\[
\binom{s}{K-J}\binom{n-s}{J}.
\]
The logarithm of the first factor is at most $2\sqrt{KK'}/\ln 2$ since $\ln(1+t)\le\sqrt t$ for $t\ge0$ and $\log_2\binom{s}{j}\le s h(j/s)$ for $s>0$. The second costs at most $J\log_2 n$ bits. Independence and uniformity on shells give $\mathbb E J=(\mathbb E K)^2/n$. Therefore
\[
H(Y,Y'\mid S,K,K')\le 2r+\frac{2}{\ln 2}(\mathbb E\sqrt K)^2+
\frac{(\mathbb E K)^2}{n}\log_2 n.
\]
The middle term is $o(M)$ even when $M$ reaches $D^2$. On $K\le\sqrt n$ one has $\mathbb E[K\mathbf1_{K\le\sqrt n}]\le 2M/\log_2 n$, so Cauchy--Schwarz bounds the square of that part of $\mathbb E\sqrt K$ by $2M/\log_2 n$. On $K>\sqrt n$ one has $\mathbb E[\sqrt K\mathbf1_{K>\sqrt n}]\le 2M/n^{1/4}$. Thus the whole bound is $o(M)$, as claimed. This proves $R(X)\ge\beta A(X)$ in the low entropy regime for all sufficiently large $n$.

\subsection{Sharpness}

For independent Bernoulli coordinates of bias $a$, any rank-$j$ projection has entropy at least $j/2$ by conditioning on all coordinates except a set of pivot columns. Hence $A=n/2$ and $R=n(F(1/2)-1/2)=\beta n/2$. Both functionals are unchanged by invertible affine changes of coordinates since subspaces correspond bijectively and translations preserve entropy.

\subsection{Common subspace for arbitrary conditional mixtures}

Let $(X,U),(X',U')$ be independent copies with arbitrary finite $U$. Assume that each conditional law of $X$ given $U$ is exchangeable in the same coordinates. Define
\[
A_c=\min_{L\le G}\{2H(X\bmod L\mid U)+\dim L-H(X\mid U)\},\qquad
R_c=H(X+X'\mid U,U')-H(X\mid U).
\]
Then $R_c\ge(\beta-O(\log n/n))A_c$ uniformly in the ensemble and its weights. The constant is asymptotically sharp already when $U$ is constant. One may also apply a common invertible linear map and translate separately in each fiber. The minimizing subspace in the definition is chosen once for the entire ensemble.

\begin{proof}
Use $H(X\mid U)$ to choose the regime. In the middle regime compare shells conditional on $U,U',W,W'$. The conditional laws are still independent uniform shells. With $x=\mathbb E h(W/n)$ unchanged, $|H(X\mid U)-nx|\le D$ and $H(X+X'\mid U,U')\ge nF(x)-2D$. The same two trial subspaces work for the whole ensemble.

Near full entropy put $u=H(P\mid U)$ and $T=n-1-H(X\mid P,U)$. Use $E,G$ as the common trial subspaces. For every value $v$ of $U$ let $f_v$ and $T_v$ be the matching gain and parity defect of its conditional law. The parity gain averaged over $U,U'$ is at least $F(u)-u$ by separate convexity. For the remaining entropy, further condition on $P,W'$ and the independent template permutation as before. Since $(W',U')$ is independent of $U$, the resulting gain is at least
\[
\mathbb E f_U(m)\ge (\mathbb E m) T/(2k).
\]
The same type bound implies $\mathbb E m/(2k)\to 1/2$.

Near zero entropy, use the common choices $0,\langle\mathbf1\rangle$ and put $z=H(X\mid Y,U)$. The conditional bit argument with side information $(Y,U)$ gives
\[
R_c\ge H(Y\mid U)-H(Y,Y'\mid S,U,U')+F(z)-z.
\]
Here $M=\mathbb E\log_2 g_K\le H(Y\mid U)\le D^2$, since every conditional law is uniform within each class-size shell. The unconditional law of each representative is exchangeable, so the preceding counting argument gives
\[
H(Y,Y'\mid S,U,U')\le H(Y,Y'\mid S)=o(M)
\]
for $M>0$. If $M=0$ then $Y$ is constant. This completes the proof.
\end{proof}

\end{document}